\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[width=152mm,height=235mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{marine}{RGB}{26,71,102}
\hypersetup{colorlinks=true,allcolors=marine,pdftitle={CGI 87 — Omitting Primes on Infinite Root Towers: Finite Descent and a Sharp Threshold at Three Roots},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\M}{\mathcal M}
\newcommand{\OO}{\mathcal O}

\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\numberwithin{equation}{section}
\title[Omitting primes on infinite root towers]{CGI 87 --- Omitting Primes on Infinite Root Towers:\\
Finite Descent and a Sharp Threshold at Three Roots}
\author{Rui Hao}\date{}
\begin{document}
\begin{abstract}
Consider an infinite tower of compatible roots over the complex plane
with the integers or the Gaussian integers removed. A continuous
family of unordered roots with leafwise holomorphic coefficients
descends to a finite level if every root omits the positive primes.
For one or two output roots, each ordinary integer has constant
multiplicity. A cubic family omits every positive prime and takes
the value $4$ precisely over the base point $3/2$.
More generally, finite descent holds whenever the omitted set
contains at least $cM^\alpha$ integers in every sufficiently large
interval $[M,2M]$ for some $c,\alpha>0$. We obtain an algebraic
relation for each nonconstant irreducible factor. The degree of
the inverse projection is at most $1/\alpha$ and belongs to
$\{1,2\}$ for the integer lattice or $\{1,2,4\}$ for the Gaussian
lattice. Above exponent $1/2$, a criterion for integer-valued
polynomials characterizes constant integer multiplicities.
\end{abstract}
\maketitle
\begin{center}
\small This is the eighty-seventh paper in the series \emph{Complex Geometry of Integers}.
\end{center}

\subsection*{Two roots and three roots at the same base point}
Let $u$ vary in the complex plane with the integers removed.
We may also keep track of a compatible sequence of roots of $u$.
Suppose that the output is an unordered pair of complex numbers,
counted with multiplicity. Its sum and product vary continuously
on the tower and holomorphically along each local choice of branches.
If both numbers avoid every positive prime and $4$ occurs at
$u=1.5$, then $4$ occurs with the same multiplicity at every point
of the tower (Corollary~\ref{cor:primes}). For example, the pair
$\{4,u\}$ always contains exactly one copy of $4$.

With three roots we can arrange for $4$ to occur over just one base
point. Take all roots of
\[
              (t-1)(t-2)(t-3)-4u=0.
\]
A prime root $p$ would force $u=(p-1)(p-2)(p-3)/4$.
This is zero for $p=2$ and an integer for odd $p$, since $p-1$
and $p-3$ are even. All these base points have been removed.
At $u=1.5=3/2$ the polynomial factors as
\[
       (t-4)\bigl((t-1)^2+2\bigr),
       \qquad t\in\{4,\ 1+\ii\sqrt{2},\ 1-\ii\sqrt{2}\}.
\]
Substitution of $t=4$ forces $u=3/2$. This example works on
every tower by projection to the base. It still works after removing
the entire Gaussian lattice.

The prime $2$ matters even for a single output. The function $2u+1$
omits all odd primes and takes the value $4$ at $u=3/2$.
It takes the value $2$ at $u=1/2$.

\section{An arithmetic condition on inverse images}

Let $K=\Q$ or $\Q(\ii)$, with ring of integers $\OO$. Let
$0\in A\subseteq\OO$ and let $\Lambda\subseteq\C$ satisfy
\begin{equation}\label{eq:dense}
 \#(\Lambda\cap\Z\cap[M,2M])\ge c_0 M^\alpha
       \qquad(M\ge M_0)
\end{equation}
for some $c_0,\alpha>0$. Examples include the positive primes with
any $\alpha<1$, by the prime number theorem.
Consider a polynomial
\begin{equation}\label{eq:inverse}
 D(z,t)=t^d+\sum_{j=1}^d D_j(z)t^{d-j},\qquad
 D(z,\lambda)=0,\ \lambda\in\Lambda\quad\Longrightarrow\quad
 \e^z\in A.
\end{equation}
Assume $d\ge1$ and the coefficients are entire and bounded on
$\re z\le0$. No period or growth bound on the right is assumed.

\begin{theorem}\label{th:main}
Under \eqref{eq:dense} and \eqref{eq:inverse} the coefficients
of $D$ are polynomials in $\e^{z/m}$ for some positive integer $m$.
For each monic irreducible factor $E$ over $\M(\C)$ with nonconstant
coefficients there is a unique absolutely irreducible polynomial
$F(t,u)\in K[t,u]$, monic in $t$, such that
\begin{equation}\label{eq:F}
 E(z,t)\mid F(t,\e^z),\qquad
 F(\lambda,u)=0,\ \lambda\in\Lambda\quad\Longrightarrow\quad u\in A .
\end{equation}
Both variables occur. The degree $e=\deg_u F$ satisfies
$e\le 1/\alpha$. More precisely, the curve $F=0$ has a birational
polynomial parametrization over $K$ of the form
\begin{equation}\label{eq:poly}
 t=b+c w^e,\qquad u=S(w),\qquad c\ne0,\qquad
 e\in\begin{cases}\{1,2\},&K=\Q,\\ \{1,2,4\},&K=\Q(\ii).\end{cases}
\end{equation}
\end{theorem}

Here $\M(\C)$ is the field of meromorphic functions on the plane.
The condition on $F$ is also sufficient. Every monic factor of
$F(t,\e^z)$ over this field has entire coefficients bounded on
the left and satisfies \eqref{eq:inverse}. Constant roots outside
$\Lambda$ may be added with arbitrary multiplicities.

\begin{corollary}\label{cor:poly}
If $\alpha>1/2$, or more generally if the count in \eqref{eq:dense}
divided by $\sqrt M$ is unbounded in addition to \eqref{eq:dense},
each $F$ is a scalar multiple of $P(t)-u$ with
$P\in K[t]$ nonconstant and $P(\Lambda)\subseteq A$.
Write $P=c Q^h$ with $Q$ monic and the multiplicities of its
distinct zeros relatively prime. The complete list of nonconstant
irreducible factors is
\begin{equation}\label{eq:blocks}
                    Q(t)-a\e^{z/h},\qquad a^h=c^{-1},
\end{equation}
as $P$ ranges over those polynomials. Here $Q\in K[t]$.
\end{corollary}

For the endpoint take $A=\Z$, $\Lambda=\{m^2:m\ge1\}$ and
$D=t-\e^{2z}$. The dyadic counts have order $\sqrt M$ and the
inverse equation is $t=u^2$. Likewise $D=t-\e^{4z}$ with $A=\Z[\ii]$ and fourth powers
as targets gives $e=4$. These examples have no polynomial
inverse $u=P(t)$ along their curves. The left bound also matters.
For $D=t-z/(2\pi\ii)$ every integer target has $\e^z=1$,
but the coefficient is not periodic.

\subsection*{Relation to earlier results}
The scalar projection in \cite[Section~3]{CGI55} maps the plane
punctured at the Gaussian integers into the plane punctured at the
ordinary integers. Here the output can have several roots and the
omitted integers can be sparse. Two other questions about towers
concern the size of a Euclidean realization of the branching
\cite{CGI81} and the separation of every fibre by two holomorphic
coordinates over the punctured plane \cite{CGI86}.
We impose arithmetic restrictions on the values of the output.
They force the output to depend on only finitely many levels.
The number of roots controls a separate property, the constancy of
integer multiplicities.

\subsection*{Ingredients and applications}
The main analytic step is to force algebraic dependence between
$t$ and $\e^z$ without assuming that a branch of $D=0$ is a
single-valued function of either variable. We use a local rescaling
at large values, then an interpolation determinant in the spirit
of Bombieri and Pila \cite{BP}. The inverse branch and the auxiliary
polynomial may both depend on the scale. A uniform zero count for
resultants removes this dependence. For $\alpha>1/2$ this argument
gives the polynomial inverse directly. The more precise classification
for small positive $\alpha$ uses Siegel's theorem on integral points
\cite{ABP}. Related uses of integral points on curves recording
multiple preimages occur in \cite{Za}.

Section~\ref{sec:tower} applies the result to inverse limits of root
coverings. For background on such limits and function expansions
see Burgos and Verjovsky \cite{BV}. In our setting continuity,
leafwise holomorphy and omission of the targets force descent to
a finite level. We allow a fixed additional finite branched covering
and do not assume a series expansion.

\section{Rescaling at large values}

We record a rescaling argument for monic polynomials
$B(z,t)=t^b+\sum_{j=1}^b B_j(z)t^{b-j}$ with holomorphic coefficients.
Use either the circles $|z|=\e^x$ or the lines $\re z=x$, for all
sufficiently large $x$. In the line case assume boundedness on
every finite closed vertical strip in the domain. Write
\[
 \Phi(x)=\log\max\bigl(1,\max_j\sup |B_j(z)|^{1/j}\bigr)
\]
on these sets. It is convex by the three-circles or three-lines
theorem. Let $\mu$ denote its right derivative.

\begin{lemma}\label{le:scale}
If $\mu(x)\to+\infty$, there are $x_s\to+\infty$,
$\nu_s\to+\infty$, $M_s=\e^{\Phi(x_s)}$ and points $z_s$ of
the corresponding circles or lines for which, along a subsequence,
\begin{equation}\label{eq:scale}
 M_s^{-b} B(Z_s(v), M_s u)
 \ \longrightarrow\ \e^{bv} B_*(u\e^{-v}),\quad
 Z_s(v)=
 \begin{cases}
 z_s\e^{v/\nu_s}&\text{on circles},\\
 z_s+v/\nu_s&\text{on lines}.
 \end{cases}
\end{equation}
Convergence is locally uniform in $(v,u)\in\C^2$ and $B_*$ is a
monic polynomial with a nonzero root. If $\Phi(y)\e^{-y}$ is
unbounded as $y\to\infty$, the sequence can be chosen to make
$\Phi(x_s)\e^{-x_s}\to\infty$. If $\mu(x)\to\lambda\in(0,\infty)$,
the same limit holds with $\nu_s=\lambda$.
\end{lemma}
\begin{proof}
In the unbounded derivative case choose $y_s\ge s$ with
$\mu(y_s)\ge s^4$, taking $\Phi(y_s)\e^{-y_s}\to\infty$ when
required. Starting there, advance from $\tau$ to
$\tau+4s/\mu(\tau)$ until
\[
       \mu(\tau+4s/\mu(\tau))\le(1+1/s)\mu(\tau).
\]
The total advance before stopping is at most $4s(s+1)/\mu(y_s)$.
An infinite iteration would contradict local boundedness of the
derivative. Set $\nu_s=\mu(\tau)$ and $x_s=\tau+2s/\nu_s$.
Thus $x_s-y_s=o(1)$, preserving the growth requirement.
For bounded real $a$, uniformly on compact intervals,
\[
              \Phi(x_s+a/\nu_s)-\Phi(x_s)=a+o(1).
\]
For finite positive limiting derivative this follows directly with
$\nu_s=\lambda$ and arbitrary $x_s\to\infty$.

Take $z_s$ nearly attaining the maximum, with one index $j$ fixed
on a subsequence and $|M_s^{-j}B_j(z_s)|\to1$. By the displayed
estimate the normalized coefficient functions in $v$ are locally
bounded. Pass to a subsequence converging on compact sets.
Each limit $L_j$ satisfies $|L_j(v)|\le\e^{j\re v}$, so Liouville's
theorem gives $L_j(v)=c_j\e^{jv}$. Some $|c_j|=1$,
which proves the assertion.
\end{proof}

\subsection*{Covering a target interval}
For each $u_0\in[1,2]$ and a fixed nonzero root $\xi$ of $B_*$
choose $v_0$ with $u_0\e^{-v_0}=\xi$. The limit in
\eqref{eq:scale} at $u=u_0$ has an isolated zero there. Choose a
bounded open disc $V$ around $v_0$ with no boundary zeros.
By Rouch\'e's theorem there is a complex neighbourhood of $u_0$
where, for all sufficiently large $s$, the left side has a zero
in $V$ and none on the boundary, as a function of $v$. Finitely
many closed real subintervals with these neighbourhoods cover
$[1,2]$. We take each subinterval with a fixed positive margin
inside its corresponding neighbourhood. This argument allows
multiple limiting roots.

\begin{lemma}\label{le:type}
Assume the target count \eqref{eq:dense}. Any polynomial satisfying \eqref{eq:inverse} with entire coefficients
has coefficients of at most exponential type. If the coefficients
are bounded on the left and at least one is nonconstant, its
circle maximum satisfies
\begin{equation}\label{eq:type}
                  c r\le\Phi(\log r)\le C r\qquad(r\gg1)
\end{equation}
for positive constants depending on the polynomial.
\end{lemma}
\begin{proof}
For a failure of the upper estimate, Lemma~\ref{le:scale} on circles
gives $\log M_s/r_s\to\infty$ with $r_s=\e^{x_s}$. Each of at least
$c_0 M_s^\alpha$ integer targets is attained with $|z|\le 2r_s$,
by the interval covering. In that disc the number of possible
nonzero values of $\e^z$ in $\OO$ is $O(\e^{4r_s})$. Each has
$O(1+r_s)$ logarithms in the disc, each supporting at most $b$
targets. This is impossible.

For the lower estimate bound all $|B_j|^{1/j}$ by $L\ge1$ on
the left. Some $|B_j(z_*)|^{1/j}>L$ by Liouville's theorem.
In the right half-disc $|z|<r$, $\re z>0$, the harmonic measure
of its semicircle is
\[
                  h_r(z)=\frac2\pi\arg\frac{r+\ii z}{r-\ii z}.
\]
Its boundary values are zero on the diameter and one on the open
arc. Subharmonic comparison gives
\[
 0<\log(|B_j(z_*)|^{1/j}/L)
        \le h_r(z_*)\,(\Phi(\log r)-\log L)
\]
for all large $r$. Since $h_r(z_*)=O(1/r)$, this proves
\eqref{eq:type}.
\end{proof}

\section{From moving branches to a fixed algebraic relation}

Fix a factor $E$ as in Theorem~\ref{th:main}, and let $b=\deg_t E$.
Its coefficients are entire. Indeed, near a possible pole the
roots of the monic $D$ remain bounded, so the elementary symmetric
functions of any subset are locally bounded off the pole.
The same reasoning gives the left bound for $E$. It inherits
\eqref{eq:inverse}. Applying \eqref{eq:type} to $E$ shows that
$\mu(x)\asymp\e^x$ for large $x$, by taking secant slopes to $x+1$
and to $x-L$ for a sufficiently large fixed $L$. Thus in
Lemma~\ref{le:scale} we have
\begin{equation}\label{eq:scales}
      \nu_s\asymp r_s,\qquad \log M_s\asymp r_s .
\end{equation}
On each bounded disc $V$ of the target covering, $Z_s$ is injective
for large $s$ and its image is contained in $|z-z_s|\le C_1$.

\begin{lemma}\label{le:branch}
For arbitrarily large $M=M_s$ there is a real interval $I$ of length
$W\le M$ in $[M,2M]$ containing at least
$c M^\alpha/(\log M)^2$ integer targets, and a holomorphic function
$z(t)$ in a complex $c'W$-neighbourhood of $I$ with
\[
   E(z(t),t)=0,\quad |z(t)|\le r_s+C_1,\quad
           |\e^{z(t)}|\le W^{C_2}.
\]
Here $c,c',C_2>0$ are independent of $s$.
\end{lemma}
\begin{proof}
Choose one of the finitely many target intervals, scaled by $M$,
containing at least a fixed fraction of the targets. The entire
function
\[
                J(z)=\Res_t(E(z,t),\partial_z E(z,t))
\]
is nonzero as a function, by irreducibility and
$0\le\deg_t\partial_z E<b$. It has at most exponential type by
Lemma~\ref{le:type}, Cauchy's estimate and the determinant formula.
Jensen's formula about a point where $J\ne0$ gives $O(r_s)$ zeros
in $|z|\le r_s+C_1$. For each such zero there are at most $b$
exceptional values of $t$. Away from these values, all the zeros in
$V$ of $v\mapsto E(Z_s(v),t)$ are simple.

Cut the chosen interval at the real parts of the exceptional values.
In a gap $(a,a+L)$ divide the left half into the intervals at
distances $[2^{-j-1}L,2^{-j}L]$ from $a$, $j\ge1$, keeping those
of length at least one. Do the same at the right end. This discards
only $O(1)$ integers per gap, including possible endpoints, and
leaves $O((\log M)^2)$ intervals by \eqref{eq:scales}.
There are $O(r_s+1)=O(\log M)$ gaps, so the discarded integers
number $O(\log M)=o(M^\alpha)$ in total. One retained interval
$I$ therefore has the asserted count. Its length $W$ satisfies
$W+1\gg M^\alpha/(\log M)^2$, which gives
$\log W\ge(\alpha/2)\log M$ for all sufficiently large $M$. Its complex
$c'W$-neighbourhood misses all exceptional values for sufficiently
small fixed $c'$ and stays within the scaled target neighbourhood.
There are no boundary zeros in $V$ there. The zeros in $V$ form a
nonempty finite unbranched covering, by compactness over closed
subdiscs and the implicit function theorem. The neighbourhood is
convex, so one branch gives $z(t)$ by composition with $Z_s$.
The bound $|z(t)|\le r_s+C_1=O(\log M)$ now gives
$|\e^{z(t)}|\le W^{C_2}$ with $C_2$ independent of $s$.
\end{proof}

\begin{proposition}\label{prop:alg}
There is a nonzero $H\in K[t,u]$ of degree at most
$\lfloor1/\alpha\rfloor$ in $u$ with $E\mid H(t,\e^z)$.
\end{proposition}
\begin{proof}
Put $L=\lfloor1/\alpha\rfloor+1$ and choose
$1/L<\beta<\alpha$. Divide $I$ into $\lceil W^\beta\rceil$
equal pieces and take one with at least
$c M^{\alpha-\beta}/(\log M)^2$ integer targets, adjusting $c$.
Write $U(t)=\e^{z(t)}$ on the neighbourhood in Lemma~\ref{le:branch}
and take $t_0$ to be an integer nearest the midpoint of $I$.

For a large fixed positive integer $k$ consider the $N=kL$ functions
\[
             (t-t_0)^a U(t)^j,\quad 0\le a<k,\quad 0\le j<L .
\]
Evaluate them at any $N$ distinct integer targets in the chosen
piece. The determinant lies in $\OO$, since $U$ takes values in $A$
there. Its absolute value is bounded by
\begin{equation}\label{eq:det}
   C_{k,L}\,
   W^{Lk(k-1)/2+C_2 kL(L-1)/2-\beta N(N-1)/2}.
\end{equation}
Indeed, divide each column by $W^{a+C_2j}$ and use the variable
$(t-t_{\rm mid})/W$ about the piece midpoint. The resulting
functions are bounded by constants on a fixed disc. The nodes lie
in a disc of radius $W^{-\beta}$. Successively replacing evaluation
rows by divided differences extracts the Vandermonde product.
The remaining entries are bounded by Cauchy's integral formula
for divided differences on a fixed smaller circle. This proves
\eqref{eq:det}.

The quadratic coefficient in $k$ in the exponent is
$L(1-\beta L)/2<0$. Fix $k$ making the exponent negative.
Every such determinant vanishes for large $M$, since nonzero
elements of $\OO$ have modulus at least one. Form the matrix with a row for every integer target in
the chosen piece and a column for each of the $N$ monomials.
For large $M$ there are at least $N$ rows. The uniform bound
\eqref{eq:det} forces all $N$-row minors to vanish simultaneously.
The matrix has rank less than $N$ over $K$. A single nonzero
kernel vector gives a polynomial $H_s\in K[t,u]$ of degrees less than $k,L$ that vanishes
on all the sampled pairs in that piece.

The functions
\[
                    R_s(z)=\Res_t(E(z,t),H_s(t,\e^z))
\]
lie in a fixed finite-dimensional space of entire functions of
exponential type. This follows by expanding the determinant in the
coefficients of $E$ and powers of $\e^z$. Every nonzero function
in that space has $O(1+r)$ zeros in $|z|\le r$, uniformly over
the space. To see this, fix a basis and normalize the coefficient
vector to norm one. Finitely many fixed point evaluations give an
injective linear map, since all point evaluations together separate
the space. At one of those points the function therefore has modulus
bounded below uniformly. Apply Jensen's formula there, doubling a
radius that contains the required disc.

Each sampled pair gives a zero in $|z|\le r_s+C_1$ and at most
$b$ targets correspond to one zero. Their number divided by $b$
exceeds every fixed multiple of $1+r_s$ for large $s$. Hence
$R_s\equiv0$. Taking one such $H_s$ and using irreducibility proves
the claim.
\end{proof}

\section{Polynomial coefficients and the inverse curve}

Choose an irreducible factor $F$ of $H$ over $\C$ with
$E\mid F(t,\e^z)$. Such a factor involves both variables, since
$E$ is monic irreducible with at least one nonconstant coefficient.
It is unique up to a scalar even among all irreducible relations.
Otherwise the resultant in $t$ of two distinct relations would
be a nonzero polynomial vanishing on the image of $\e^z$.

\subsection*{All sheets occur}
The shifts $E(z+2\pi\ii j,t)$, $j\in\Z$, are monic irreducible
factors of $F(t,\e^z)$ in $\M(\C)[t]$, so their set is finite.
Let $m$ be the least positive period in this integer action.
Each coefficient of $E$ descends to a holomorphic function of
$\e^{z/m}$ on $\C^\times$. Boundedness on the left removes the
singularity at zero. By Lemma~\ref{le:type} the growth at infinity
is polynomial, by choosing $0\le\im z\le2\pi m$. Thus each
coefficient is a polynomial in $\e^{z/m}$. Taking a common multiple
over all factors proves the coefficient assertion for $D$.

The product over the distinct translates of $E$ is invariant
under $z\mapsto z+2\pi\ii$ and hence equals $P_0(t,\e^z)$ for a
polynomial $P_0$ monic in $t$. Distinct translates are coprime in
$\M(\C)[t]$. Consequently $P_0$ divides $F$ in $\C[u,t]$, by
monic division and substitution $u=\e^z$. Irreducibility permits
the normalization $F=P_0$. In particular, for every $u\ne0$
every root in $t$ occurs on a translate of $E$. Since $0\in A$,
this proves the implication in \eqref{eq:F} at all values.
Conversely, for an $F$ as specified in Theorem~\ref{th:main},
the monic factors after substitution inherit the root condition,
entireness and the left bound by the local root estimate used
above.

For all but finitely many integer targets $k$, the polynomial
$F(k,u)$ has degree $e$ and has $e$ distinct roots in $\OO$.
On dividing by the leading coefficient in $u$, each lower
coefficient is a rational function of $t$ taking values in $\OO$
at these integers. Such a rational function belongs to $K(t)$.
Indeed the equations for a numerator and denominator with their
given degree bounds are linear over $K$. A nonzero solution over
$K$ exists by finite rank, and its denominator cannot vanish
identically. Equality at infinitely many points proves the claim.
Polynomial division over $K$ now shows that the rational function
belongs to $K[t]$. The proper fraction tends to zero along those
integers while its values lie in a fixed fractional lattice,
by clearing the denominators of the polynomial part.
Primitivity of $F$ forces its leading coefficient in $u$ to be
constant. Using monicity in $t$ to fix the scalar gives $F\in K[t,u]$.

\subsection*{The linear case}
If $\alpha>1/2$, Proposition~\ref{prop:alg} already gives $e=1$.
For $e=1$ the preceding argument yields $P(t)-u$ up to a scalar
with $P\in K[t]$ and $P(\Lambda)\subseteq A$. Factoring $P$ over
$K$ shows that $P=c Q^h$ as in Corollary~\ref{cor:poly}, since
the exponents of its irreducible factors are divisible by $h$.
The factors in \eqref{eq:blocks} are irreducible in $\M(\C)[t]$.
In fact, the curve $Q(t)=a\e^{z/h}$ projects to the $t$-plane
minus the zeros of $Q$ as the pullback of an exponential covering.
Loops about the zeros shift the logarithm index by their
multiplicities. These generate $\Z$, so the curve is connected.
It is smooth by the $z$ derivative, and the projection to $z$ is
finite and proper by monicity. Deleting the preimages of the
locally finite branch values and any coefficient poles of a proposed
factorization leaves a connected surface. A proper factorization
would split its unbranched covering into disjoint groups of roots.
This proves the claim. No integral point theorem is needed in
this range of exponents.

\section{Ordering all inverse values}

We prove the stronger assertion \eqref{eq:poly}.
Divide $F$ by its constant leading coefficient in $u$ and
form the curve of ordered roots $(t,u_1,\ldots,u_e)$ over the
complement of the discriminant in the $t$-line. Let $C_0$ be the
affine closure of one complex irreducible component. Over that
open line the ordered-root cover is finite unbranched and each
component maps onto it. Each integer target there gives an integral
point of $C_0$, since \emph{all} its inverse values lie in $\OO$.
These points are Zariski dense on the curve. In particular $C_0$
is defined over $K$. Indeed, in each bounded degree the polynomials
vanishing on those points have a basis over $K$ by linear algebra.

Let $\widetilde C$ be its smooth projective model. Each $u_i$ is
integral over $K[t]$, so the points at infinity are precisely the
poles of $t$. By Siegel's theorem \cite{ABP}, $\widetilde C$
has genus zero and there are at most two such points.
All the chosen points above the unbranched locus lift to $K$-points.

\begin{lemma}\label{le:onepole}
There is just one pole of $t$.
\end{lemma}
\begin{proof}
Suppose there were two. Over a fixed finite extension $K'$ choose a
rational coordinate $v$ on the projective line sending these points
to zero and infinity. Both $v$ and $v^{-1}$ are integral over
$K'[t]$, since they are regular over the finite $t$-line on the
normalization. Fix monic equations for them. Clearing denominators
gives a positive integer $b$ such that $bv$ and $b/v$ take
algebraic integer values in $K'$ at the chosen lifts. For
$M\le t\le2M$ the absolute values of both under all embeddings
are $O(M^C)$ by the monic equations.

The ideal of $bv$ divides $(b^2)$, giving finitely many possibilities.
For each principal ideal fix a generator. The ratios to that generator
are units whose archimedean logarithms are $O(1+\log M)$ in absolute
value. By Dirichlet's unit theorem their number is
$O((1+\log M)^{[K':\Q]})$, including torsion. Since $v$ determines
$t$, this contradicts \eqref{eq:dense}.
\end{proof}

The unique pole is $K$-rational. Take a coordinate $w$ over $K$
sending it to infinity. Then $t,u_1,\ldots,u_e$ are polynomials
in $w$ over $K$. The permutations of the coordinates $u_i$ that
preserve $C_0$ act simply transitively on each generic fibre of
the ordered cover. Indeed two orderings differ by a unique
permutation, which preserves the component if both orderings lie
there, since components are disjoint over the open line. This
group acts transitively on the indices as well. The projection
$(t,u_1,\ldots,u_e)\mapsto(t,u_1)$ dominates the irreducible
curve $F=0$, so all $e$ values occur in the first position over
a generic $t$.

The group is a finite subgroup of the affine group of the $w$-line
over $K$, since it fixes the pole. Translating the average of the
orbit of zero to zero makes it a group of multiplications by roots
of unity in $K$. A faithful transitive action of an abelian group
has trivial stabilizers. Applying this to the indices shows the
group has order $e$. Hence $t$ has degree $e$ as a polynomial in
$w$ and is invariant under the $e$th roots of unity. This yields
$t=b+cw^e$, with $e$ as in \eqref{eq:poly}. The projection to
$(t,u_1)$ has degree one by equality of the two degrees over $t$,
giving the claimed birational parametrization.

Finally, at the chosen lifts $w$ lies in a fixed fractional lattice
by integrality over $K[t]$, with $|w|=O(M^{1/e})$.
For $K=\Q$ this gives $O(M^{1/e})$ possibilities directly.
For $K=\Q(\ii)$ the lattice points also satisfy
$\im(b+cw^e)=0$. In a square of side $O(M^{1/e})$ this nonzero
real polynomial has $O(M^{1/e})$ lattice zeros. Fix one coordinate
and count the finitely many roots in the other, allowing finitely
many exceptional lines on which the polynomial vanishes identically.
We obtain the upper bound
\[
                     \#(\Lambda\cap\Z\cap[M,2M])=O(M^{1/e}).
\]
This completes Theorem~\ref{th:main} and the remaining case of
Corollary~\ref{cor:poly}.

\section{Omitted values on towers of roots}\label{sec:tower}

Put $X=\C\setminus A$ and let $\pi:Y\to X$ be a finite proper
holomorphic map of Riemann surfaces of degree $r$, allowing
branching. This includes $Y=X$ with the identity map. Take
$1=n_0\mid n_1\mid\cdots$ strictly increasing. Over $y\in Y$
write $u=\pi(y)$ and adjoin compatible roots $w_{n_j}$ of $u$,
with $w_1=u$ and $w_{n_j}^{n_j/n_i}=w_{n_i}$ for $i\le j$.
Write $Y_\infty$ for the resulting inverse limit, and $Y_j$ for
its projection retaining $y$ and $w_{n_j}$.

A continuous map to $\Sym^d(\C)$ means a continuous family of monic
degree-$d$ polynomials in $t$, represented by their coefficients.
Its values count roots with multiplicity. We require the coefficients
to be holomorphic in $y$ upon choosing compatible local root
branches. At branch points of $\pi$ we use the coordinate on $Y$.
No labeling of the output roots is imposed.

\begin{theorem}\label{th:tower}
If a map as above on $Y_\infty$ omits $\Lambda$ in every root,
it factors holomorphically through some $Y_j$.
On the logarithmic pullback
\[
     Y_{\log}=\{(z,y):\e^z=\pi(y)\},\qquad
     w_{n_j}=\e^{z/n_j},
\]
let $p$ be its least positive integer period under the shifts
$(z,y)\mapsto(z+2\pi\ii k,y)$. This period exists.
Descent to $Y_j$ is equivalent to $p\mid n_j$.
\end{theorem}

\begin{proof}
Write $B(z,y,t)$ for the polynomial on $Y_{\log}$. Multiply
over the $r$ points of $\pi^{-1}(\e^z)$ with local multiplicities,
obtaining $G(z,t)$ monic of degree $rd$. Symmetry gives holomorphic
coefficients away from the holes
$\mathcal E=\{z:\e^z\in A\}$. At a branching point of $\pi$,
symmetric products are holomorphic by the local power-map
description, or by boundedness and removability.

\subsection*{Filling the holes}
Fix $z_0\in\mathcal E$ and use the exterior variable
$\xi=1/(z-z_0)$. On every sufficiently large $|\xi|$ the polynomial
has no root in $\Lambda$. Use the circle maximum of Section~2
in this variable. If the right derivative tends to a positive
finite limit or to infinity, the rescaling and target covering
produce such roots at arbitrarily large $|\xi|$. Indeed the
centres escape to infinity and the rescaling changes their moduli
by bounded factors. In either case $M_s\to\infty$.
Thus the derivative has limit at most zero and the nonnegative
convex maximum is bounded above. All coefficients extend across
$z_0$. The extended $G$ satisfies \eqref{eq:inverse}.

\subsection*{The left bound}
Each coefficient of $G$ is uniformly bounded on every finite
closed vertical strip. In a slightly enlarged strip the holes
come from finitely many elements of $A$ and repeat periodically.
Remove disjoint open discs of a sufficiently small common radius
about them. The remaining base values in the original strip and
the boundary circles of the removed discs lie in a compact subset
of $X$. Its preimage in $Y_\infty$ is compact by properness and
the inverse limit description. Continuity gives a common bound,
which extends inside the discs by the maximum principle.

Apply the line form of Lemma~\ref{le:scale} to $G(-z,t)$ on the
right. Any positive limiting slope, finite or infinite, would give
targets where $|\e^{-z}|<1$, impossible since $A\subseteq\OO$.
Thus the maximum stays bounded on the right, giving the required
left bound on $G$.

\subsection*{Descent}
Theorem~\ref{th:main} gives a positive integer period $m$ for
$G$ under logarithmic shifts. The surface $Y_{\log}$ has at most
$r$ connected components, since it maps finitely and properly to
the connected punctured logarithm plane. On each component every
shift of $B$ by a multiple of $m$ is a monic divisor of the same
$G$ over the meromorphic function field. There are only finitely
many choices, even when $G$ has repeated factors. Thus the shift
orbit of $B$ is finite and $p$ exists.

Shifts by $n_j$ converge pointwise to the original values as
$j\to\infty$, since they fix each earlier level and we have
continuity in the inverse limit. The orbit is finite, so these
shifts eventually fix $B$. Finally $Y_{\log}$ maps onto every $Y_j$
by taking logarithms, with fibres exactly the shifts by multiples
of $n_j$. Invariance gives holomorphic descent by local logarithms.
The image of $Y_{\log}$ is dense in $Y_\infty$ by surjectivity at
every finite level, so the descended map agrees everywhere.
Necessity of invariance is immediate.
\end{proof}

\subsection*{Explicit blocks and dependence on the additional cover}
For the identity cover and $\alpha>1/2$, apply
Corollary~\ref{cor:poly} to $G=B$. For each distinct $P=cQ^h$ fix
one $a$ with $a^h=c^{-1}$. The multiplicities of
\[
           Q(t)-a\e^{2\pi\ii j/h}\e^{z/h},\qquad j\in\Z/h\Z,
\]
form a cyclic list. Different $P$ cannot share a block since two
polynomials agreeing on infinitely many values of $t$ coincide.
The period $p$ is the least common multiple of the least positive
periods of these lists, with the empty least common multiple equal
to one. Indeed a shift permutes each list cyclically and factorization
is unique. Only the periods need divide an available $n_j$.
For instance on the tower of powers of three with $A=\Lambda=\Z$,
$t^2-u$ gives a valid pair of roots although the two individual
square-root branches are unavailable.

There is also a sufficient condition for these same blocks to
describe $B$ independently of the point of $Y$ over $u$.
Suppose $\pi$ has a totally ramified point over each of two distinct
values in $X$. For every nonconstant polynomial $P$ at least one
of those values has a simple preimage under $P$. Otherwise for
$\deg P=d'$ each fibre would contribute at least $d'/2$ zeros
of $P'$ counted with multiplicity, exceeding $d'-1$.

Consider the connected logarithmic curve of one block in
\eqref{eq:blocks}. Delete the inverse images of $A$ and of the
branch values of $\pi$ in the allowed base. The remaining curve
is connected, since the first deletion is locally finite and the
second is locally finite in the remaining surface. Near a simple
preimage of the chosen nonzero value the $t$-coordinate is a local
parameter and $u=P(t)$ is locally invertible. A small loop about
this point lifts closed to the logarithmic curve and induces an
$r$-cycle on the sheets of $\pi$. Its pullback cover is therefore
connected. The same loop argument on the logarithm plane gives
connectedness of $Y_{\log}$. Deleting further locally finite branch
loci leaves the block irreducible over $\M(Y_{\log})$ by the
connected covering argument of Section~4. Thus $B$ is a product
of whole blocks of $G$ and constant factors, with fixed multiplicities.
It is independent of the additional sheet. This applies, for
example, to $y^r=f(u)$ with $f$ squarefree and at least two zeros
in $X$.

In contrast, for $A=\Lambda=\Z$ the finite map $u=y^2+1$ over
$X$ admits the scalar $y$, which omits all integers and distinguishes
the two sheets. The branch value $1$ lies outside $X$ in this example.
To retain one totally ramified point take $A=\Z\setminus\{1\}$
and $\Lambda=\{1,2,\ldots\}$. Now $1\in X$. A positive integer
value of $y$ would give $u=y^2+1\in A$, so $y$ omits $\Lambda$
and distinguishes the two sheets away from $1$. Finite descent
holds in both examples.

\subsection*{Dependence of the level on the output}
 There is no common
level bound even for scalar outputs on the identity cover, since
$w_{n_j}$ omits $\Z$ when $A=\Lambda=\Z$ and has least period
$n_j$. If the omission requirement is dropped,
$\sum_{j\ge1}2^{-j}w_{n_j}$ converges locally uniformly and does
not descend to any finite level. At a positive nonintegral base
choose positive roots and shift by $n_j$. No real part increases
and the next one strictly decreases.

\section{Omitting primes and the multiplicity of integer roots}
Return to the identity cover, with $A=\OO$ and $X=\C\setminus\OO$.
Fix a tower as in Section~\ref{sec:tower} and write $X_\infty$
for its inverse limit. All outputs are continuous with leafwise
holomorphic coefficients, as in that section. Multiplicities
count roots of the output polynomial, without a choice of labels.

\begin{proposition}[Polynomial criterion]\label{prop:criterion}
Let $S\subseteq\Z$ satisfy \eqref{eq:dense} in place of $\Lambda$
with $\alpha>1/2$. For a fixed integer $D\ge1$ the following
conditions are equivalent.
\begin{enumerate}
\item For every output of degree $1\le d\le D$ whose roots all
omit $S$, the multiplicity of each $k\in\Z$ is constant on
$X_\infty$.
\item Every polynomial $H\in K[t]$ of degree at most $D$ with
$H(S)\subseteq\OO$ satisfies $H(\Z)\subseteq\OO$.
\end{enumerate}
\end{proposition}
\begin{proof}
Suppose 2 fails at \(k\). The witness \(H\) is nonconstant.
Divide \(H(t)-u\) by its leading coefficient in \(t\) to obtain a monic
family. All its roots omit \(S\). The root \(k\) occurs precisely over the
allowed base point \(u=H(k)\), contradicting 1.

Conversely suppose 2 holds. Apply the logarithmic pullback in the proof
of Theorem~\ref{th:tower} with the identity cover and deletion
set \(\OO\). That proof extends the coefficients across the holes and
establishes the left half-plane bound. By Corollary~\ref{cor:poly} each irreducible
factor with nonconstant coefficients has the form
\[
 Q(t)-a e^{z/h},\qquad P(t)=cQ(t)^h,\qquad
 a^h=c^{-1},\qquad P(S)\subseteq\OO,
\]
where \(u=e^z\), \(Q\in K[t]\), \(c\in K^\times\), and \(h\ge1\).
The bound \(\deg Q\le d\) is essential, since \(\deg P\) may be larger.

Choose \(b\in\OO\setminus\{0\}\) with \(bQ\in\OO[t]\). Let \(\delta\ne0\)
generate the ideal of all \(bQ(s)\), \(s\in S\), using that \(\OO\) is
principal. Then \(H=bQ/\delta\) maps \(S\) into \(\OO\) and its values
there generate the unit ideal. So do their \(h\)-th powers, since no
prime ideal contains all of them. As \(P=c(\delta/b)^h H^h\), a finite
linear combination over \(\OO\) of the values \(P(s)\) gives
\(c(\delta/b)^h\in\OO\). Since \(\deg H=\deg Q\le d\le D\), condition 2 gives \(H(k)\in\OO\), hence \(P(k)\in\OO\), for every
\(k\in\Z\). Such a root of the displayed factor would force \(u=P(k)\),
excluded by the base. Thus only constant factors contribute integer
roots. By Theorem~\ref{th:tower} the output descends to some finite level.
The logarithmic pullback surjects onto that level, so the same exact
multiplicities hold throughout \(X_\infty\).
\end{proof}

\begin{corollary}[The threshold at three roots]\label{cor:primes}
Suppose every root omits all positive primes. For $d\le2$ every
ordinary integer has constant multiplicity on $X_\infty$.
In particular, if no integer is a fixed root, all roots omit $\Z$.
The conclusion about multiplicities fails for $d=3$.
\end{corollary}
\begin{proof}
The number of primes in \([M,2M]\) is asymptotic to \(M/\log M\), so Proposition~\ref{prop:criterion} applies, for instance with \(\alpha=3/4\).
It remains to show that a polynomial \(H\in K[t]\) of degree at most two
taking values in \(\OO\) at the positive primes does so on \(\Z\).
Write
\[
 H(t)=A+B(t-2)+C\binom{t-2}{2}.
\]
The primes \(2,3\) give \(A=H(2)\) and \(B=H(3)-H(2)\) in \(\OO\).
The primes \(5,7\) then give
\[
 3C=H(5)-A-3B,\qquad 10C=H(7)-A-5B.
\]
Thus \(C=10C-3(3C)\in\OO\). The binomial polynomial takes integer values
on all of \(\Z\), including negative arguments. This proves the claim.
The full prime set supplies the growth hypothesis. The four evaluations
enter only after reduction to polynomials.
For $d=3$ the cubic in the opening example has a simple root at
$4$ over $3/2$ and no root at $4$ over any other base point.
\end{proof}

The polynomial test concerns integer values on subsets, a subject
studied for the primes, including divided differences, in \cite{Ch}.
Here Proposition~\ref{prop:criterion} transfers the degree bound
from the output to the polynomial test even when the exponent $h$
in \eqref{eq:blocks} is large.

\subsection*{The deletion set}
If we remove only zero and the positive primes, the scalar output
$u$ itself avoids every positive prime and takes the value $4$.
For $\OO=\Z[\ii]$ the corollary still concerns ordinary integers.
For instance, the two roots of $t(t-1)=2u$ avoid $\Z$ since
$k(k-1)/2\in\Z$ for every $k\in\Z$. They include $\ii$ at the
allowed point $u=(-1-\ii)/2$.

\subsection*{Additional finite covers}
Let \(S\) and \(D\) be as in Proposition~\ref{prop:criterion}, in particular with \(\alpha>1/2\). Suppose that every root of a degree-\(d\) output on the tower over an additional finite proper cover of degree \(r\) omits \(S\). Multiply the output
polynomials over each fibre with local multiplicities as in Theorem~\ref{th:tower}.
When \(rd\le D\) and condition 2 of Proposition~\ref{prop:criterion} holds, the product has constant integer
multiplicities. Each individual output then has locally constant integer
multiplicities. Indeed, isolate \(k\) by a small circle excluding all
other product roots. Nearby the same number of product roots stays
inside, all equal to \(k\). The count for the individual output is locally
constant by continuity. Global constancy follows on each connected component.

For instance, on a tower containing \(w_2\), use the additional cover
\(y^2=u\). The scalar \(y/w_2\) takes both values \(1,-1\) on disjoint
open and closed subsets. It omits every positive prime, although no single
integer is its value on the whole space.

\section*{Reproducibility}
Run \texttt{python3 -B verify.py} in the \texttt{anc} directory of
the source archive. The first program checks finite inverse fibres,
interpolation determinants and periodicity. The second checks the
quadratic interpolation identities, the cubic example and root
permutations. The driver compares both outputs with the supplied
logs. The analytic estimates and infinite-level conclusions follow
from the proofs above.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on arithmetic preimages and finite descent in towers of roots. He requested the comparison of two and three output roots at the base point 1.5 and the inclusion of the prime omission criterion.

ChatGPT and Codex assisted with the mathematical arguments, the examples, the verification programs and the preparation of the manuscript. AI generated most of the manuscript.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this work for AI training or fine-tuning.

\end{document}